\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,hmargin=1in,top=.82in,bottom=.82in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{14568A}
\newcommand{\papertitle}{Lambert sums over products of distinct primes}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={twinheterodox},
pdftitle={\papertitle},pdfsubject={Irrationality and linear independence of Lambert sums indexed by the number of prime factors}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\dist}{\operatorname{dist}}
\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 1, 2026}
\begin{document}
\maketitle

\begin{abstract}
The sum of \(1/(2^{pq}-1)\) over all unordered pairs of distinct primes
\(p,q\) is irrational. More generally, for each integer base \(b\ge2\),
let \(S_j(b)\) be the sum of \(1/(b^m-1)\) over squarefree integers \(m\)
with exactly \(j\) prime factors. We prove that \(1,S_1(b),S_2(b),\ldots\)
are linearly independent over \(\Q\). Equivalently, if \(\omega(n)\)
counts the distinct prime divisors of \(n\), then
\(\sum_{n\ge1}P(\omega(n))b^{-n}\) is irrational for every nonconstant
rational polynomial \(P\).
\end{abstract}

\section{Letting both primes vary}

Erd\H{o}s and Graham asked whether the sum of \(1/(2^m-1)\) over an
arbitrary infinite set of positive integers \(m\) is irrational
\cite[p.~62, (iii)]{eg}. This question remains open in general
(\href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem~257}).

For integers \(b\ge2\) and \(j\ge1\), let \(S_j(b)\) be the sum of
\(1/(b^m-1)\) over all \(m\) that are products of exactly \(j\) distinct
primes.
Even the case of prime exponents was a longstanding question of
Erd\H{o}s. Tao and Ter\"av\"ainen proved that the prime sum
\(S_1(2)=\sum_{p\ \mathrm{prime}}1/(2^p-1)\) is irrational
\cite[Theorem~1.3]{tt}.

What happens when each exponent is a product of two distinct primes?
We prove that the sum of \(1/(2^{pq}-1)\) over all pairs of primes
\(p<q\) is irrational. Each exponent \(m=pq\) occurs once in
\[
 S_2(2)=\sum_{p<q}\frac{1}{2^{pq}-1}
 =\frac{1}{2^6-1}+\frac{1}{2^{10}-1}+\frac{1}{2^{14}-1}
  +\frac{1}{2^{15}-1}+\cdots .
\]
The pair sum remains irrational after subtracting any rational multiple
of the prime sum.

When \(q\) is the next prime after \(p\), there is one exponent \(pq\)
per prime \(p\), and \(1/(pq)<1/p^2\). The reciprocal sum of the
exponents is finite, so the sparse Lambert theorem \cite[Theorem~1]{sparse}
proves this subseries irrational even with arbitrary signs. For the full
set of pairs, fix \(p=2\) and let \(q\) run through the odd primes.
These exponents \(2q\) already have divergent reciprocal sum.

The finite-multiplier theorem \cite[Theorem~1]{powers} proves
irrationality when the smaller prime \(p\) ranges over a fixed finite set
and \(q\) ranges over all primes greater than \(p\). Restricting to
\(p\le y\) therefore gives an irrational sum for each cutoff \(y\ge2\).
These sums increase to \(S_2(2)\) as \(y\to\infty\), and a limit of
irrational numbers can be rational.

\begin{theorem}\label{thm:main}
For every integer \(b\ge2\), put
\[
 S_j(b)=\sum_{p_1<\cdots<p_j}\frac{1}{b^{p_1\cdots p_j}-1}
 \qquad(j\ge1),
\]
where the \(p_i\) are primes. Then \(1,S_1(b),S_2(b),\ldots\) are
linearly independent over \(\Q\).
\end{theorem}

The proof in Sections~\ref{sec:cancel}--\ref{sec:detect} uses the
coefficients of these sums. Since \(1/(b^m-1)=\sum_{r\ge1}b^{-rm}\),
the exponent \(m\) contributes one copy of \(b^{-n}\) exactly when \(m\mid n\).

For \(n=30\), the pair exponents that contribute are
\(6,10,15\), giving coefficient \(3\). In general, choosing \(j\)
of the distinct primes dividing \(n\) determines one such exponent. Thus
\begin{equation}\label{eq:divisors}
 S_j(b)=\sum_{n\ge1}\binom{\omega(n)}{j}b^{-n},
 \qquad \omega(n)=\#\{p\text{ prime}:p\mid n\}.
\end{equation}
With \(x=\omega(n)\), the coefficients of \(b^{-n}\) in \(S_1(b)\) and
\(S_2(b)\) are \(x\) and \(\binom{x}{2}=x(x-1)/2\). The coefficient in
\(S_2(b)-cS_1(b)\) is therefore the quadratic \(\binom{x}{2}-cx\)
for every \(c\in\Q\).

More generally, the binomial polynomials, together with \(1\), form a
basis of \(\Q[x]\), and \(\sum_{n\ge1}b^{-n}=1/(b-1)\). By
\eqref{eq:divisors}, Theorem~\ref{thm:main} is equivalent to the
irrationality of \(\sum_{n\ge1}P(\omega(n))b^{-n}\) for every
nonconstant \(P\in\Q[x]\). These series converge absolutely.

\paragraph{Earlier results.}
Under a quantitative prime tuples conjecture, Pratt proved \(S_1(b)\)
irrational for every integer \(b\ge2\) \cite[Theorem~1.3]{pratt}.
Tao and Ter\"av\"ainen prove the base-two case unconditionally and
describe the extension to all integer bases, leaving the details to the
reader \cite[discussion after Theorem~1.3]{tt}. Jha's criterion for
additive functions \cite[Theorem~1.1]{jha} and the elementary proof
in \cite[Theorem~1]{powers} each prove irrationality for all these
bases. This supplies degree one. Sections~\ref{sec:cancel}--\ref{sec:detect}
treat degrees two and higher, including prime pairs.

Duverney and Tachiya take all squarefree exponents and vary the base
through \(2,2^2,2^3,\ldots\). The resulting sums and \(1\) are linearly
independent over \(\Q\) \cite[Corollary~1.2 and Example~1.1]{dt}.
Theorem~\ref{thm:main} fixes the base and varies the number of prime factors.

Their example also recalls the M\"obius identity
\(\sum_{m\ge1}\mu(m)/(2^m-1)=1/2\). Separating \(m=1\) and grouping
by prime count gives \(S_1(2)-S_2(2)+\cdots=1/2\). For every integer \(b\ge2\),
\[
 S_1(b)-S_2(b)+S_3(b)-S_4(b)+\cdots=\frac{1}{b(b-1)} .
\]
Indeed, the coefficient of \(b^{-n}\) on the left is
\(\sum_{j\ge1}(-1)^{j-1}\binom{\omega(n)}j\), equal to one for \(n>1\)
and zero for \(n=1\). The regrouping is absolute since each squarefree
exponent occurs once. Cook uses the same identity to group exponents
by parity \cite[\S11]{cook}. Every nonempty finite truncation is
irrational by Theorem~\ref{thm:main}, even with arbitrary nonzero
rational coefficients.

\paragraph{Why force many primes at one place?}
Suppose a position in the base-\(b\) series has \(T\) prescribed prime
divisors and \(Y\) others. Its pair count is
\begin{equation}\label{eq:pairs}
 \binom{T+Y}{2}=\binom{T}{2}+TY+\binom{Y}{2}.
\end{equation}
Each extra prime pairs with all \(T\) prescribed primes. A large \(T\)
offsets the small weight \(b^{-k}\) at position \(k\). For a polynomial \(P\)
of degree at least two the growing slope \(P'(T)\) plays the same role.

Discarding \(m\) terms and multiplying the remainder by \(b^m\) gives
a shifted tail. Rationality gives all such tails a common denominator.
We use the signed tails of \cite[\S3, Lemma~4]{powers} to cancel the
first \(K\) positions by matching numerators and equalizing the number
of distinct primes lost in division. At one surviving position we
prescribe \(T\) primes.

Under rationality the amplified term, up to a shift common to all samples,
would approach the integers in mean distance as \(K\) grows. Subtracting two
independent samples cancels the shift, so their difference must also
approach the integers. We choose \(T\) so that the limiting second moment
of this difference exceeds its limiting fourth moment.
Section~\ref{sec:detect} turns that excess into a positive lower bound
for the mean distance from the integers.

\section{Cancelling the early positions}\label{sec:cancel}

\paragraph{Proof of Theorem~\ref{thm:main}.}
Fix an integer \(b\ge2\). For \(P(x)=ax+c\) with \(a\ne0\) and
\(a,c\in\Q\), equation~\eqref{eq:divisors} gives
\(\sum_{n\ge1}P(\omega(n))b^{-n}=aS_1(b)+c/(b-1)\), which is
irrational by the prime case. Now let \(P\in\Q[x]\) have degree
\(d\ge2\) and suppose that its series is rational.
Multiplying \(P\) by a nonzero integer, we can assume
that \(P\in\Z[x]\), its leading coefficient \(c_d\) is positive, and
the series itself is an integer. For each integer \(m\ge0\) the tail
\begin{equation}\label{eq:tails}
 \mathcal T(m)=\sum_{k\ge1} b^{-k}P(\omega(m+k))
 \quad\text{belongs to }\Z.
\end{equation}
Indeed, it differs from \(b^m\mathcal T(0)\) by an integer.
Integer tails and signed differences of shifts also enter the proof
of Tao and Ter\"av\"ainen \cite[\S5]{tt}.

If each cancellation doubled the number of tails, cancelling \(K\)
positions would give \(2^K\) tails, exhausting the factor \(2^{-K}\)
at base two. The next lemma uses twelve tails per block of four
positions. Taking \(K=4g\) and \(s=12^g\) gives
\(s b^{-K}\le(12/16)^g\to0\). We retain the positions from \(K+1\)
through \(J=K+K^2\).

Index the tails by integer pairs \((u,v_u)\). We will choose positive
integers \(a,A\) common to all tails and let \(n\) vary in a residue
class that makes every starting point \(m_u\) integral. Then
\[
 m_u=\frac{n-Av_u}{a+Au},\qquad
 m_u+k=\frac{n+ka+A(ku-v_u)}{a+Au}.
\]
At a fixed depth \(k\), equal values of \(ku-v_u\) give the same
numerator. Through depth \(K\) we balance the signs on each common
numerator. Once division removes the same number of distinct primes,
the corresponding terms cancel. At each retained depth we need
distinct numerators. Lemma~\ref{lem:balance} will also separate
different depths, so we can prescribe primes at just one surviving term.

\begin{lemma}[{\cite[Lemma~4]{powers}}]\label{lem:array}
There are \(s\) integer pairs \((u,v_u)\) with distinct nonnegative
\(u\), \(0\le v_u\le Ku\), and signs \(\sigma_u\in\{-1,1\}\). They
include \((0,0)\) of sign \(+1\), and \(\log(2+\max u)=O(K\log(2K))\).
For each \(1\le k\le K\) the signs sum to zero on each fiber of
\(u\mapsto ku-v_u\). For each \(K<k\le J\) all these projections
are distinct.
\end{lemma}
\begin{proof}
We use the direction-polynomial construction for vanishing line sums
\cite[\S2]{ht}. Set \(C=10(J+1)\). In the block of four positions
\(\ell+i\), \(\ell=4t\), \(i=1,2,3,4\), use four vectors whose first
coordinates are respectively \(2,3,C,1\) times \(C^{2t}\). Each vector
has second coordinate \(\ell+i\) times its first. Take subset sums of
the vectors in all blocks \(0\le t<g\), with sign given by parity of
subset size. Toggling the vector at position \(k\) leaves \(ku-v\)
fixed and reverses the sign, so each early fiber cancels.

Within a block, the second vector is the sum of the first and fourth.
After opposite copies cancel, these three choices leave the following
six pairs of digits at place \(C^{2t}\).
\[
\begin{array}{c|rrrrrr}
 U&0&1&2&4&5&6\\
 V-\ell U&0&4&2&10&8&12\\
 \text{sign}&+&-&-&+&+&-
\end{array}
\]
The third vector makes an independent binary choice in place
\(C^{2t+1}\). This gives twelve choices per block with distinct first
coordinates, \(u<C^{2g}\), and \(v\le Ku\). The empty subset gives the
specified positive sign. For a retained position put \(w=k-\ell\ge5\).
The six projected digits are \(0,w-4,2w-2,4w-10,5w-8,6w-12\), in
strictly increasing order. The binary place gives \(0,w-3\). All
digits lie in \([0,C)\), so the radix expansion separates the projections.
\end{proof}

Write \(q_u=a+Au\), \(B_u=Av_u\), and \(\rho_{u,k}=kq_u-B_u\).
Then \(m_u+k=(n+\rho_{u,k})/q_u\). Dividing a common numerator by
different \(q_u\) can remove different numbers of distinct primes.

\begin{samepage}
Suppose the common numerator has \(r\) distinct prime divisors and the
two divisions leave \(r-1\) and \(r-2\). The prime counts differ by one.
The pair counts differ by
\(\binom{r-1}{2}-\binom{r-2}{2}=r-2\), which varies with the
numerator.\par
\end{samepage}
To cancel the pair counts exactly, we arrange for the two
divisions to remove the same number of primes.
For example, division by \(5\) removes one distinct prime if the
quotient is coprime to \(5\). Division by \(7\cdot11\) also removes
just one if \(7\) still divides the quotient and \(11\) does not.
We implement this adjustment simultaneously at all the early positions.

\begin{lemma}\label{lem:balance}
For all sufficiently large \(K\) one can choose pairwise coprime
integers \(q_u>1\), offsets \(B_u\ge0\), an integer \(M\), and a
nonempty residue class of \(n\) modulo
\(W_0=\prod_u q_u\rad(q_u)\), with the following properties.
\begin{enumerate}
\item Each \(m_u=(n-B_u)/q_u\) is an integer. For \(n>\max B_u\) and
 \(1\le k\le K\), one has
 \(\omega(m_u+k)=\omega(n+\rho_{u,k})-M\). At each such \(k\) the
 values of \(\rho_{u,k}\) are equal on each fiber in Lemma~\ref{lem:array}.
\item All \(\rho_{u,k}\) with \(K<k\le J\) are distinct, including
 across different \(k\). At each such position \(m_u+k\) is coprime to
 \(W_0\).
\item The size bound is
 \[
 \log\big(2+W_0+\max_u B_u+\max_{u,\,1\le k\le J}|\rho_{u,k}|\big)
 \le \exp(O(K\log(2K))).
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
Choose \(D=4(J+1)(1+\max u)+4(1+\max v_u)\). Then \(D>J\) and
it exceeds every absolute difference \(|u-w|\) and
\(|k(u-w)-v_u+v_w|\) for \(k\le J\).
Put \(A=D!\) and seek \(q_u=a+Au,\ B_u=A v_u\) with \(a\equiv1\bmod A\).
Thus \(\rho_{u,k}=ka+A(ku-v_u)\), giving the required fibers at fixed
\(k\). Also \(\rho_{u,k}\equiv k\bmod A\), which separates distinct
positions \(k\le J\). Each \(q_u\) has all its prime factors above \(D\).
A common prime factor of \(q_u,q_w\) would divide \(u-w\), so the
dilations are pairwise coprime.

We need enough prime factors in each \(q_u\) to equalize their
contributions at \(K\) different positions. Set \(M=s^2\). For each
\(u\) reserve \(M\) primes \(r>D\), disjoint across \(u\), and impose
\(a\equiv-Au\bmod r\). Let \(V\) be \(A\) times the product of all
reserved primes. The Chinese remainder theorem (CRT) gives one class
for \(a\bmod V\), and exactly the \(M\) primes reserved for \(u\)
among the primes of \(V\) divide \(q_u\). We may take the first \(sM\)
primes after \(D\). By Bertrand's postulate the last is at most
\(2^{sM}(2D)\), so \(\log V\le\exp(O(K\log(2K)))\). This bound also
uses \(\log(D!)\le D\log D\) and the size bound of Lemma~\ref{lem:array}.

Take \(Z=V^4\) and sample \(a\) uniformly from its class in \((Z,2Z]\).
Then \(q_u\le3Z\). For \(p\nmid V\), divisibility of \(a+Au\) selects
one residue of the progression index modulo \(p\), so its probability
is \(1/p+O(V/Z)\). Summing to \(Z^{1/4}\) and allowing at most
five larger prime factors per \(q_u\) gives
\[
 \E\big(\omega(q_u)-M\big)\ll 1+\log\log Z\ll K\log(2K).
\]
Here we used the prime harmonic sum \(\sum_{p\le x}p^{-1}=\log\log
x+O(1)\). Fix an \(a\) for which the sum over \(u\) of the nonnegative
excesses \(e_u=\omega(q_u)-M\) is \(O(sK\log(2K))\). Thus
\(K e_u\le M\) for every \(u\) once \(K\) is large.

For each \(u\), assign \(e_u\) different prime factors of \(q_u\) to
each \(k=1,\ldots,K\), with disjoint assignments. Choose \(t_u\) modulo
\(\rad(q_u)\), the product of the distinct prime factors of \(q_u\).
Give it residue \(-k\) at the primes assigned to \(k\), and residue
zero at the unassigned primes. To prescribe the quotient
\((n-B_u)/q_u\) modulo every prime dividing \(q_u\), we lift the
congruence for \(n\) from modulus \(q_u\) to modulus
\(q_u\rad(q_u)\). Impose
\begin{equation}\label{eq:balancecrt}
 n\equiv B_u+q_u t_u\pmod{q_u\rad(q_u)}\qquad\text{for every }u .
\end{equation}
The moduli are coprime. Now \(m_u\equiv t_u\bmod\rad(q_u)\).
All these primes exceed \(J\), so exactly \(e_u\) of them divide
\(m_u+k\) at each early \(k\). Multiplication by \(q_u\) adds
\(\omega(q_u)-e_u=M\) distinct primes there. This proves the first
assertion.

At a retained \(k\) the same rule gives \(\gcd(m_u+k,q_u)=1\).
For a prime \(r\mid q_w\), \(w\ne u\), reduce \(n+\rho_{u,k}\) modulo
\(r\). Equation~\eqref{eq:balancecrt} gives \(n\equiv Av_w\), and
\(a\equiv-Aw\), so the residue is
\(A[k(u-w)-v_u+v_w]\). The bracket is nonzero by retained separation
in Lemma~\ref{lem:array}, and its absolute value is less than \(D<r\).
Thus this prime also misses \(m_u+k\). Finally,
\(\log W_0\le2s\log(3Z)\), and the formulas for \(B_u,\rho_{u,k}\)
give the stated bounds.
\end{proof}

\section{Amplifying one surviving position}

At every \(k\le K\), the signs on each fiber cancel and
Lemma~\ref{lem:balance} gives the same prime count throughout the
fiber. Thus the early contributions cancel for any function of
\(\omega\). For our polynomial \(P\), rationality also makes the
signed sum of shifted tails \(\sum_u\sigma_u\mathcal T(m_u)\) an
integer by \eqref{eq:tails}. We single out \((u,k)=(0,K+1)\),
whose sign is positive, and write \(\rho_*=\rho_{0,K+1}\).
Pratt's conditional argument also singles out the first position after
the controlled block and bounds its prime count from below
\cite[Proposition~2.1(3)]{pratt}. Here we prescribe individual primes
at that position to amplify the variation in the number of remaining
prime factors.

We will sample \(n\) in \((X,2X]\) with \(X=\exp(\exp L)\).
The modulus of the progression constructed below has double logarithm
\(O_{P,b}(K\log(2K))\), so taking \(K\log(2K)=o(L)\) leaves many
sample points. Taking \(L=o(K^2)\) also lets \(b^{-J}\) absorb the
factor \((\log X)^d=\exp(dL)\) in the discarded tail.
Both conditions hold for \(L=K^{3/2}\).

At depth \(K+1\), write \(Y\) for the number of unprescribed prime
divisors. Its standard deviation is asymptotic to \(\sqrt L\) by
Lemma~\ref{lem:moments}. Prescribing \(T\) primes there gives \(TY\)
pairs with one prime of each kind, as in \eqref{eq:pairs}. Their
weighted count fluctuates on the scale \(b^{-(K+1)}T\sqrt L\).
For the polynomial \(P\), the slope \(P'(T)\) takes the place of \(T\). Choose
\begin{equation}\label{eq:amplification}
 T=\left\lfloor\left(\frac{b^{K+1}}{4d c_d\sqrt L}\right)^{1/(d-1)}
       \right\rfloor,\qquad
 \lambda=b^{-(K+1)}P'(T).
 \qquad\text{Then }\lambda\sqrt L\longrightarrow \tfrac14 .
\end{equation}
The factor \(b^{K+1}\) compensates for the weight of the chosen
position. The constant \(1/4\) will let two moments detect a positive
distance from the integers.

Choose \(T\) distinct primes above
\(2+2\max_{u,k\le J}|\rho_{u,k}|+\max q_u\). For each such prime
impose \(n\equiv-\rho_*\) modulo that prime. These prescriptions are
compatible with \eqref{eq:balancecrt}. Each of the \(T\) primes divides
the distinguished argument, and separation of the retained shifts
excludes it from every other retained argument. Let \(W\) be \(W_0\)
times the product of the \(T\) primes. We can choose successive primes
above the threshold. Since \(T=\exp(O_{P,b}(K))\), Bertrand's postulate
and Lemma~\ref{lem:balance} give
\begin{equation}\label{eq:size}
 \log W\le \exp(O_{P,b}(K\log(2K))),\qquad W=X^{o(1)} .
\end{equation}
In particular \(X/W\to\infty\) and \(\max B_u=o(X)\).

Sample \(n\) uniformly from this progression modulo \(W\) in \((X,2X]\).
For each retained \((u,k)\) let \(Y_{u,k}\) count the primes outside
\(W\) that divide \(m_u+k\). Here and below a prime outside \(W\)
means one that does not divide \(W\). By Lemma~\ref{lem:balance} the
actual prime count is \(Y_{u,k}\) at every retained argument except
the distinguished one, where it is \(T+Y_*\).

\begin{lemma}\label{lem:moments}
Set \(h=\max(d,4)\) and \(R=X^{1/(4h)}\). For any retained argument
write \(Y\) for its count and \(Z_R\) for the count restricted to
primes at most \(R\). Then \(0\le Y-Z_R=O_h(1)\), and
\(\E(1+Y)^j\ll_h(1+L)^j\) for \(1\le j\le h\), uniformly in the
argument. Let \(U\) be the sum of independent Bernoulli variables
indexed by \(p\le R,\ p\nmid W\), with success probabilities \(1/p\).
Then
\begin{equation}\label{eq:momentmodel}
 \big|\E Z_R^j-\E U^j\big|\ll_h X^{-1/2}\quad(1\le j\le h),
 \qquad \operatorname{Var}(U)\sim L .
\end{equation}
\end{lemma}
\begin{proof}
Since \(1\le m_u+k\le3X\), there are at most \(O_h(1)\) prime
divisors exceeding \(R\). For distinct primes \(p_1,\dots,p_i\nmid W\),
divisibility of \(m_u+k\) by their product imposes the single
congruence \(n\equiv-\rho_{u,k}\) modulo that product. Counting the
progression indices in an interval gives the probability
\[
 (p_1\cdots p_i)^{-1}+O(W/X).
\]
In a power of \(Z_R\), repetitions of a prime impose its condition
just once. Expanding the \(j\)th power and comparing term by term
with the independent model gives an error \(O_h(R^j W/X)\), which is
\(O_h(X^{-1/2})\) by \eqref{eq:size}, for large \(K\).

The harmonic sum of primes dividing \(W\) is
\(O(1+\log\log\log(3W))\). Indeed, split at \(\log(3W)\), use the
prime harmonic sum below the split, and bound the remainder by
\(\omega(W)/\log(3W)\). This loss is \(O_{P,b}(\log(2K))=o(L)\)
by \eqref{eq:size}. Also \(\log\log R=L+O_h(1)\). Hence
\(\E U=\sum_{p\le R,\,p\nmid W}1/p\sim L\). Subtracting the bounded
sum of \(1/p^2\) gives the variance estimate. Grouping the terms of
\(\E U^j\) by their number \(i\) of distinct indices bounds their
sum by \(O_h(\sum_{i=0}^j(\E U)^i)\). Moment comparison and the bounded
difference \(Y-Z_R\) give the asserted uniform bound for \(Y\).
\end{proof}

We can now discard all but a constant and a multiple of the prime
count at our distinguished position. Write \(\|x\|=\dist(x,\Z)\)
and let \(Z_*\) be \(Z_R\) there. We claim that
\begin{equation}\label{eq:grid}
 \E\|\gamma+\lambda Z_*\|=o(1),
 \qquad \gamma=b^{-(K+1)}P(T).
\end{equation}
There are three errors to bound. First, truncate the signed tails
after \(J\). Since \(\omega(m_u+k)\le\log(2X+k)/\log2\), the total
discarded is at most
\[
 O_{P,b}\big(s b^{-J}((\log X)^d+(J+1)^d+1)\big)=o(1)
\]
uniformly, by summing the geometric tail with a polynomial factor.
Here \(J=K+K^2\) dominates \(dL=dK^{3/2}\) in the logarithm of
this bound. Second, all ordinary retained terms have combined mean
absolute contribution
\[
 \ll_{P,b} s b^{-K}(1+L)^d=o(1)
\]
by Lemma~\ref{lem:moments} and the saving \((3/4)^g\). No estimate of
correlations between different retained positions enters this bound.

Third, at the distinguished position expand
\[
 P(T+Y_*)=P(T)+P'(T)Y_*+
 O_P\big((1+T)^{d-2}(1+Y_*)^d\big).
\]
After multiplication by \(b^{-(K+1)}\), the error in mean is
\(\ll_{P,b}b^{-K}(1+T)^{d-2}(1+L)^d=o(1)\). Indeed,
\(b^{-K}T^{d-1}\asymp_{P,b}L^{-1/2}\), and \(T\) grows exponentially
in \(K\). Replacing \(Y_*\) in the linear term by \(Z_*\) costs
\(O_h(|\lambda|)=o(1)\). Together with exact early cancellation,
these estimates bound the mean distance of \(\gamma+\lambda Z_*\)
from the integer \(\sum_u\sigma_u\mathcal T(m_u)\), proving \eqref{eq:grid}.

\section{Detecting the fluctuation}\label{sec:detect}

Every integer \(m\) satisfies \(m^2\le m^4\). Thus if the second
moment of a random variable exceeds its fourth, it must take values
away from the integers. The inequality \(x^2-x^4\le2\|x\|\) below
turns the excess into a lower bound on the mean distance.
To apply this test, take two independent samples to eliminate the
unknown translate \(\gamma\).
Let \(Z_*'\) be an independent copy of \(Z_*\) and put
\(D_K=\lambda(Z_*-Z_*')\). The triangle inequality in
\eqref{eq:grid} gives \(\E\|D_K\|=o(1)\) under rationality. We use
the independent copies and fourth-moment test of \cite[\S5]{powers}
on the single amplified count.

Let \(U'\) be an independent copy of the Bernoulli sum in
Lemma~\ref{lem:moments}, and write \(v=\operatorname{Var}(U)\sim L\).
In \(U-U'\) the prime contributions are independent, centered and
bounded by one. Their variances sum to \(2v\). Expanding the
fourth power gives
\[
 \E(U-U')^2=2v,\qquad \E(U-U')^4=3(2v)^2+O(v).
\]
Indeed, terms using two indices twice give three times the square of
the total variance after the diagonal correction. The sum of the
individual fourth moments and the sum of squared individual variances
are each \(O(v)\). By independence of the copies, the moments of
each difference through order four are polynomials in the raw moments
of one copy. Equation~\eqref{eq:momentmodel} therefore transfers both
identities to \(Z_*-Z_*'\) with additional error
\(O_h(X^{-1/2}(1+L)^4)=o(1)\).
Using \(\lambda\sqrt L\to1/4\), we obtain
\begin{equation}\label{eq:gap}
 \lim_{K\to\infty}\big(\E D_K^2-\E D_K^4\big)
 =\frac18-\frac{3}{64}=\frac5{64}.
\end{equation}
For every real \(x\), \(x^2-x^4\le2\|x\|\). For \(|x|\le1/2\) use
\(x^2\le |x|\). For \(1/2\le |x|\le1\) factor out \(1-|x|\) and
use \(x^2(1+|x|)\le2\). For \(|x|\ge1\) the left side is
nonpositive. Equation~\eqref{eq:gap} now gives
\(\liminf_{K\to\infty}\E\|D_K\|\ge5/128\), contradicting the
convergence to zero forced by rationality. This proves irrationality
for every \(P\) of degree at least two. In particular, at \(b=2\)
the quadratic \(P(x)=\binom{x}{2}-cx\) gives the irrationality of
\(S_2(2)-cS_1(2)\) for every \(c\in\Q\), including the prime-pair
sum itself when \(c=0\). Together with the linear case,
\eqref{eq:divisors} completes the proof of Theorem~\ref{thm:main}.
\hfill\(\square\)

\paragraph{Verification.}
An independent AI reviewer checked the proof of Theorem~\ref{thm:main}
and its exposition in the six-page draft of December 1, 2026, and
found no mathematical gap.
The audit program, \texttt{checks/independent\_checks.py} in the source
bundle, verifies \(240{,}000\) coefficients in \eqref{eq:divisors} and
\(5{,}566{,}656\) retained projections in Lemma~\ref{lem:array} through
four blocks. On complete periods of \(2{,}310\) and \(30{,}030\) residues,
it checks the prime-count distributions and the second and fourth moments
of the difference of two independent counts. From the project directory,
\texttt{make check} runs this program and \texttt{checks/check\_prime\_products.py},
which also tests the common prime loss and the isolation of the marked primes.

\end{document}